\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{000000}
\definecolor{charcoal}{HTML}{232323}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Deterministic recovery of a stabilizer state from its label code},
 pdfauthor={Mack Grenfell},pdfsubject={Exact local conversion and copy bounds for graph states},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\color{slate}\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\C}{\mathsf C}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\loc}{\xrightarrow{\mathrm{LOCC}}}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\ii}{\mathrm i}
\newcommand{\cstab}{c_{\mathrm{stab}}}
\begin{document}
\color{ink}
\thispagestyle{first}
\begingroup
\setlength{\parindent}{0pt}
{\fontsize{22}{25}\selectfont\bfseries\color{charcoal} Deterministic recovery of a stabilizer\\state from its label code\par}
\vspace{7pt}
{\rmfamily Mack Grenfell\hfill{\color{slate}\small 16 December 2026}\par}
\endgroup\vspace{12pt}
\noindent
\begingroup\small\textbf{Abstract.}
The label code of a stabilizer state is the uniform superposition of
its Pauli labels with scalar phases erased. We give a deterministic
protocol for recovering a specified state on $s\ge2$ parties over
finite abelian groups. From $k\ge\lfloor s/2\rfloor$ code copies it
produces $2k-s+2$ outputs by local operations and classical communication (LOCC),
matching the count previously obtained for tensor restriction.
For a known qubit graph state we determine the optimal squared fidelity
under stabilizer operations by a binary rank condition.
For $G(s,1/2)$, with high probability, $\sqrt{s/2}+O(1)$ code copies
suffice for exact recovery, while $o(s^{1/4})$ copies give squared
fidelity at most $2^{-s+o(s)}$ even with postselection.\par\endgroup

\section{How many copies suffice?}
Let $T$ be a pure stabilizer state on $s$ parties. Party $i$ has
a basis indexed by a finite abelian group $G_i$. Write
$G=\prod_i G_i$. A Pauli operator sends $\ket b$ to
$\lambda\chi(b)\ket{a+b}$, with $\chi$ a character of $G$ and
$|\lambda|=1$. Its label is $(a,\chi)$. If $L_T$ is the group of
labels of the stabilizers fixing $T$, the parties start with copies of
\[
 \C_T=\frac{1}{\sqrt{|G|}}\sum_{(a,\chi)\in L_T}\ket{a,\chi}.
\]
Each party holds its own shift and character in every copy.
The parties know $T$ and have no other shared entanglement.
Local ancillas and arbitrary local unitaries are allowed. In particular,
the diagonal corrections below need not be Clifford gates.

\begin{theorem}\label{thm:main}
For $s\ge2$ and every integer $k\ge\lfloor s/2\rfloor$ there is
an exact deterministic conversion
\[
 \C_T^{\otimes k}\ \loc\ T^{\otimes(2k-s+2)}
\]
by local operations with at most $s$ rounds of simultaneous classical
broadcasts.
\end{theorem}

\noindent
For example, on ten parties five copies give two outputs.
Each extra copy processed jointly adds two outputs.
For $s=1$ no input is needed.

Diao \cite[\S6, Theorem E.5]{diao} asked whether
$(s-1)\lceil(s-1)/2\rceil$ copies for one output could be improved.
The MathProofs note \cite[\S3, Eq.~(1)]{wires} already gives the count
in Theorem~\ref{thm:main} for tensor restriction, where a product of
linear maps need only give a nonzero multiple of the target. We use
its subgroup decomposition and register change. Our contribution is
to make every measurement outcome work and to erase the auxiliary
registers without destroying interference.

\paragraph{The cost for graph states.}
Theorem~\ref{thm:main} holds in arbitrary local dimensions.
How far can the cost fall for a target with one qubit per party?
Section~\ref{sec:graphs} gives a construction for a typical graph
using its known neighbourhoods. To see what a different stabilizer
protocol could achieve, Section~\ref{sec:criterion} expresses optimal
fidelity in terms of the rank of a binary matrix. This yields a lower
bound against all such protocols in Section~\ref{sec:count}.
The minimum for arbitrary LOCC remains open here.

\newpage
\section{What the code retains}\label{sec:labels}
A pure stabilizer state spans the common fixed space of a group of
Pauli operators. Removing scalar phases is injective on this group,
since only the identity scalar fixes the state. There are only $|G|^2$ labels, so the group is finite. Averaging its elements gives the rank-one projector onto $T$.
Every nonidentity element has trace zero, by translation or character
orthogonality. Taking traces gives $|L_T|=|G|$.

Let $D$ be the projection of $L_T$ onto the shifts. We recall the
normal form in \cite[Lemma 2.2 and Eq.~(3.1)]{diao}. For a subgroup
$D\le G$, every character on $D$ extends to $G$. Indeed, to adjoin
$g$, let $m>0$ be least with $mg\in D$ and choose an $m$th root of
the character value at $mg$ as the value at $g$. This gives a
well-defined extension to $D+\langle g\rangle$. Iterate. In particular,
any character on $D$ can be applied as a product of local phases,
and the annihilator $D^\perp$ has size $|G|/|D|$.

Commutators of Paulis are scalars, hence trivial for stabilizers.
The diagonal labels therefore annihilate $D$. There are $|G|/|D|$
of them, so they give all of $D^\perp$. Two basis labels in the
support of $T$ agree under every character in $D^\perp$, hence
differ by an element of $D$. The stabilizer shifts fill this coset
with equal moduli. Translate locally to $D$ and choose a global phase.
These changes preserve the labels. We now have
\begin{equation}\label{eq:q}
 T=\frac1{\sqrt{|D|}}\sum_{a\in D} q(a)\ket a,
 \qquad q(0)=1,\qquad |q(a)|=1 .
\end{equation}
A stabilizer above $a$ gives $q(a+b)=\lambda\chi(b)q(b)$.
At $b=0$ this says $\lambda=q(a)$. Thus
\begin{equation}\label{eq:polar}
 q(a+b)=q(a)q(b)B(a,b),\qquad B(a,b)=\chi(b).
\end{equation}
The ratio on the left after dividing by $q(a)q(b)$ is symmetric.
It is a character in $b$, hence also in $a$. We call the resulting
symmetric bicharacter $B$ the polarization of $q$.

\paragraph{Two independent labels per copy.}
All extensions of $B(u,\cdot)$ occur above $u\in D$, since they
differ by elements of $D^\perp$. On each character register apply
the local factor of the Fourier transform
$\ket{\chi}\mapsto |G|^{-1/2}\sum_v\chi(v)\ket v$.
The sum over extensions vanishes off $D$ and equals
$|D^\perp|B(u,v)$ on $D$. The resource becomes
\begin{equation}\label{eq:pair}
 P_D=\frac1{|D|}\sum_{u,v\in D} B(u,v)\ket{u,v}.
\end{equation}
Here independence refers to the uniform basis probabilities, even
when the phase couples the two registers.

\paragraph{Odd order.}
If $|D|$ is odd, one copy already supplies $T$ and its complex
conjugate by local unitaries, as in \cite[\S3]{wires}.
Choose $h$ with $2h\equiv1\bmod |D|$. Change variables in
\eqref{eq:pair} by $u=x+y$, $v=h(x-y)$. This is a permutation
on each pair of local projections of $D$, extended by the identity
on the rest of the local basis. Its inverse is $x=hu+v$, $y=hu-v$.
The phase becomes $f(x)\overline{f(y)}$ with $f(x)=B(x,x)^h$.
Since $f$ has polarization $B$, the quotient $q/f$ is a character.
Apply this character to the first register and its conjugate to the
second, then restore the support shifts.

\newpage
\section{Adding labels without leaving a record}\label{sec:erase}
The protocol will need several labels whose sum ranges once over $D$.
It will also need one party to know how to compute a phase on each
whole label, using only its own coordinate. Here is the measurement
that achieves both requirements.

For a single label $a=(a_1,\ldots,a_s)$ and $1\le i\le s$ let
\[
 D_i=\{a\in D:a_1=\cdots=a_{i-1}=0\},\qquad
 L_i=\pi_i(D_i)\le G_i,\qquad D_{s+1}=\{0\},
\]
where $\pi_i$ takes coordinate $i$. Choose representatives $R_i$ for
$G_i/L_i$. Every element of $G_i$ is uniquely $r+\ell$ with
$r\in R_i$, $\ell\in L_i$. Measuring just $\ell$ uses the projectors
onto the spans of the cells $R_i+\ell$.

\begin{lemma}\label{lem:select}
Let $a_1,\ldots,a_{s-1}$ range over $D$ and $a_s$ over $D_s$,
with all choices allowed. Denote coordinate $j$ of $a_i$ by $a_{ij}$.
For each $i<s$, read $a_{ij}$ in the group basis for $j<i$ and
measure its cell for $j>i$. Broadcast all readings.
On every possible branch, $a_i$ is a function of its unmeasured
coordinate $a_{ii}$, and $z=\sum_i a_i$ takes every value of $D$
exactly once. The parties can replace the tuple coherently by $z$
using LOCC, for arbitrary amplitudes on that branch.
\end{lemma}

\begin{proof}
For $i<s$ a fixed prefix leaves a coset of $D_i$. Within it a fixed value of
$a_{ii}$ leaves a coset of $D_{i+1}$. At $j=i+1,\ldots,s$, add
an element of $D_j$ to move coordinate $j$ into the required cell.
There is one such value modulo $L_j$ and we preserve earlier
coordinates. Two solutions would differ first at some $j$ by a
nonzero element of $L_j$, impossible within a cell. Write
$a_i=\alpha_i(a_{ii})$ for the resulting function. This is immediate
for $i=s$.

Subtract one fixed lift of each prefix from its row. The possible
rows are now transversals of $D_{i+1}$ in $D_i$, including $D_s$
as the last transversal. Successively reducing modulo
$D_2,\ldots,D_{s+1}$ expresses each element of $D$ uniquely as a sum
of these rows. Restoring the lifts translates the sum within $D$.

Process the rows in order $s,s-1,\ldots,1$. At step $i$, measure
the entries $a_{ij}$ for $j>i$ in Fourier bases. With measurement bras
$|G_j|^{-1/2}\sum_w\gamma_j(w)\langle w|$, the extra phase is
\[
 \prod_{j>i}\gamma_j\big(\alpha_i(a_{ii})_j\big).
\]
Party $i$ removes it using the readings and its own $a_{ii}$. Now
replace $a_{ii}$ by $z_i$ by adding the still present entries
$a_{hi}$ for $h<i$ and the public prefix entries for $h>i$.
All these additions are local and reversible. At the end only $z$
remains. Each Fourier transcript multiplies all coefficients by the
same normalization, and distinct tuples stay orthogonal since they
give distinct $z$. This also preserves entanglement with other registers.
\end{proof}

\noindent
For three parties the order can be seen directly. Underlined entries
are public. Each column belongs to one party.
\[
\begin{pmatrix}
 a_{11}&a_{12}&a_{13}\\
 \underline{a_{21}}&a_{22}&a_{23}\\
 0&0&a_{33}
\end{pmatrix}
\longrightarrow
\begin{pmatrix}
 a_{11}&a_{12}&a_{13}\\
 \underline{a_{21}}&a_{22}&a_{23}\\
 0&0&z_3
\end{pmatrix}
\longrightarrow
\begin{pmatrix}
 a_{11}&a_{12}&a_{13}\\
 \underline{a_{21}}&z_2&0\\
 0&0&z_3
\end{pmatrix}
\longrightarrow
\begin{pmatrix}
 z_1&0&0\\
 0&z_2&0\\
 0&0&z_3
\end{pmatrix}.
\]
Here a measured entry is reset to zero after use. The reverse order
keeps each needed entry available until its last use. Related Fourier erasures occur in nonlinear quantum network
coding \cite[\S4]{network}. The representatives here need no group
complement.

\newpage
\section{The deterministic protocol}\label{sec:conversion}
Write $d=2k$ for $k\ge1$ and pair the coordinates of $(\Z/N\Z)^d$. Put
\[
 H(v)=\sum_{\ell=1}^k v_{2\ell-1}v_{2\ell},\qquad
 [v,w]=H(v+w)-H(v)-H(w).
\]
The following register change supplies all cross terms at once.
We prove it in Section~\ref{sec:arithmetic}.

\begin{lemma}\label{lem:change}
For $N\ge2$ there are a basis $v_1,\ldots,v_d$ of $(\Z/N\Z)^d$
and one more vector $v_{d+1}$ satisfying
\[
 [v_i,v_j]=1\quad(i\ne j),\qquad H(v_i)=1\quad(1\le i\le d-2).
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $s\ge3$]
Put $p=d-s+2\ge1$ and choose $N\ge2$ divisible by the exponent of $G$.
Start with the $d$ registers $U$ of $k$ copies of \eqref{eq:pair}.
Append the uniform superposition over $a_s\in D_s$ locally at party
$s$, with zeros elsewhere. Keeping $a_s$, change variables by solving
\[
 U=\sum_{i=1}^{d+1}v_i t_i,\qquad
 (t_1,\ldots,t_{d+1})=(y_1,\ldots,y_{p-1},a_1,\ldots,a_s).
\]
Each party can subtract $v_{d+1}a_s$ in its coordinates and apply
the inverse basis matrix. This is a permutation on the full local
registers. For each $a_s$ it maps $D^d$ bijectively onto $D^d$.

With $h_i=H(v_i)$, bilinearity and symmetry give the input phase
\begin{equation}\label{eq:phase}
 \prod_{\ell=1}^k B(U_{2\ell-1},U_{2\ell})
 =\prod_i B(t_i,t_i)^{h_i}\prod_{i<j} B(t_i,t_j).
\end{equation}
Indeed the exponent on the pair $i,j$ is $[v_i,v_j]$.
Perform the prefix and cell measurements of Lemma~\ref{lem:select}.
For each outcome $z=\sum_i a_i$ ranges once over $D$, independently
of the $y_j$. The outputs will be $y_1,\ldots,y_{p-1}$ and
$x=z+\sum_j y_j$. The desired phase $q(x)\prod_j q(y_j)$ has exactly
the cross terms in \eqref{eq:phase}, by \eqref{eq:polar}.

For $t_i=a_r$, party $r$ computes the phase
$q(a_r)B(a_r,a_r)^{-h_i}$ from $a_{rr}$ and the readings, and applies
it diagonally. For $t_i=y_j$ we have $i\le p-1\le d-2$.
Multiply by $q(y_j)^2/B(y_j,y_j)$, a character since numerator and
denominator both have polarization $B^2$. This completes the phase.

Erase the rows as in Lemma~\ref{lem:select}, then add the $y_j$ into
$z$. For each fixed tuple of $y_j$ the last register runs once over
$D$, so the common modulus after normalization is $|D|^{-p/2}$.
Restore the original translation on every output. All outcomes give
$T^{\otimes p}$ up to a global phase. The initial readings require one
broadcast round, and only the $s-1$ rows with nonempty suffixes
require further broadcasts.
\end{proof}

\begin{proof}[The bipartite case]
The invertible substitution $(a,b,c)\mapsto(a+c,b+c,a+b+c)$
gives $q(a+c)q(b+c)/q(a+b+c)=q(c)/B(a,b)$.
Negating $b$ gives Diao's catalytic identity
$T^{\otimes2}\otimes\overline T\simeq P_D\otimes T$
\cite[Theorem 3.1]{diao}. For each positive integer $m$, the trace
of the $m$th power of a reduced state multiplies under tensor product
and is unchanged by conjugation. Cancel the positive factor from $T$.
The power sums determine the nonzero Schmidt coefficients, so $P_D$
and $T^{\otimes2}$ are locally unitarily equivalent for two parties.
\end{proof}

\noindent
On any cut $\C_T$ therefore has the squared Schmidt rank of $T$.
A pure branch acts by product maps and cannot increase rank.
For nonproduct $T$ this makes the limiting rate of two in
Theorem~\ref{thm:main} optimal.

\newpage
\section{Constructing the register change}\label{sec:arithmetic}
We give a common polynomial formulation for all exponents. The lifting
argument at two follows \cite[\S3]{wires}.

\begin{proof}[Proof of Lemma~\ref{lem:change}]
Seek an invertible matrix $V$ such that, coefficientwise modulo $N$,
\begin{equation}\label{eq:polynomial}
 H(Vt)=Q(t)=\sum_{i=1}^d h_i t_i^2+\sum_{i<j}t_it_j,
 \qquad h_1=\cdots=h_{d-2}=1.
\end{equation}
Its columns give the desired basis. For the last vector solve
$V\trans Jv_{d+1}=\mathbf1$, where $J$ exchanges the entries of each
pair. Both matrices are invertible. It suffices to solve
\eqref{eq:polynomial} modulo each prime power dividing $N$ and
combine the solutions by the Chinese remainder theorem.

\smallskip\noindent\emph{Odd prime powers.}
Take
\[
 2Q(t)=\left(\sum_{i=1}^d t_i\right)^2+
        \sum_{i=1}^{d-2}t_i^2+(-1)^k t_{d-1}^2 .
\]
The sum in parentheses can replace $t_d$. This diagonal form has
zero or one negative square according to the parity of $k$.
We may turn any two positive squares into two negative ones. Indeed,
$u^2+v^2=-1$ is solvable modulo an odd prime because the squares
and minus one minus the squares each occupy more than half the field.
At least one coordinate is nonzero, so its derivative is a unit.
Varying that coordinate lifts the solution one digit at a time.
The columns $(u,v)$ and $(-v,u)$ give the required invertible change.
Obtain $k$ positive and $k$ negative squares, then pair them via
$a^2-b^2=2(a+b)((a-b)/2)$. This proves \eqref{eq:polynomial}.

\smallskip\noindent\emph{Modulo two.}
Choose $w\in\{d-2,d-1,d\}$ with $k-w$ congruent to $0$ or $1$
modulo four. Such a choice exists among three consecutive integers.
Set the first $w$ coefficients $h_i$ to one and the others to zero.
The polar matrix $M=I+\mathbf1\mathbf1\trans$ squares to $I$, since
$d$ is even. For a string of weight $r$, the cross terms contribute
sign $(-1)^{\binom r2}=\mathrm{Re}((1-\ii)\ii^r)$. Factoring the
sum over bits gives
\[
 \sum_{t\in\F^d}(-1)^{Q(t)}
 =\mathrm{Re}\big((1-\ii)(1+\ii)^{d-w}(1-\ii)^w\big)=2^k .
\]
Thus more than half the vectors have value zero. Choose a nonzero such
vector $u$, then a vector $v$ pairing to one with $u$. Add $u$ to $v$
if necessary to make $Q(v)=0$. The plane they span has form $xy$,
so contributes a factor two to the sign sum. Its orthogonal complement
is nondegenerate with positive sign sum. Iteration splits $Q$ into $k$
such planes. Equality of the quadratic functions gives coefficientwise
equality by evaluation on basis vectors and their pairwise sums.

\smallskip\noindent\emph{Lifting at two.}
Fix these integer coefficients of $Q$. Given a solution modulo $2^b$,
$b\ge1$, replace $V$ by $V(I+2^b A)$. The change in $H(Vt)$ divided
by $2^b$ is $t\trans MAt$ modulo two. Every homogeneous quadratic error
is represented by an upper triangular matrix. Since $M$ is invertible,
choose $A$ to cancel the error and obtain the next digit.
Invertibility persists at every step.
\end{proof}

\newpage
\section{When the graph is known}\label{sec:graphs}
Let $A$ be the binary adjacency matrix of a simple graph on $s$
labelled vertices. There is one party per vertex. The graph state
and its code are
\[
 T_A=2^{-s/2}\sum_{x\in\F^s}(-1)^{\sum_{i<j}A_{ij}x_ix_j}\ket x,
 \qquad
 \C_{T_A}=2^{-s/2}\sum_{x\in\F^s}\ket{x,Ax}.
\]
Indeed the polarization of the graph sign is $(-1)^{u\trans Av}$.
We identify characters with binary vectors using the dot product.

In $G(s,1/2)$ each edge is present independently with probability $1/2$.
The protocol may depend on $A$ throughout. This matters even for three
vertices \cite[\S5]{wires}. The empty graph and triangle have orthogonal
graph states, by summing the signs over the eight strings. Their codes
have inner product $1/4$ since the triangle matrix has a kernel of size
two. At every finite power the inputs remain nonorthogonal. A single
deterministic channel converting both would distinguish them perfectly.

\paragraph{Stabilizer operations.}
We allow finite circuits of joint local Cliffords, local pure
stabilizer ancillas, Pauli measurements and discards. We allow
classical randomness and communication, with later choices depending
on earlier results. There are no shared ancillas. Postselection may condition on any positive-probability
event in a protocol with finite output records. For exact recovery
a single successful branch suffices. Let $\cstab(A)$ be the minimum number of code copies
for a single output with postselection. Theorem~\ref{thm:criterion}
will show that this is also the deterministic minimum.

\begin{theorem}\label{thm:graph}
For large $s$ and $A$ drawn from $G(s,1/2)$, with probability $1-2^{-\Omega(\sqrt s)}$,
\[
 \sqrt{\frac{s}{4\lceil\sqrt{s}\rceil}}-1
 <\cstab(A)\le \sqrt{s/2}+O(1).
\]
The upper bound uses a partition into classes with one copy per class.
For the representation of internal edges in \eqref{eq:cliques} below,
even a partition chosen after seeing $A$ requires at least
$\sqrt{s/2}-O(\log s)$ classes with the same probability guarantee.
\end{theorem}

\noindent
Here and below the probability is over the graph. Whenever the
construction applies, its quantum success probability is one.
The lower bounds do not apply to unrestricted LOCC.
We also implement the $O(s/\log s)$ restriction of \cite[\S6]{wires}
deterministically for every supplied graph.

\paragraph{One copy per class.}
Fix an ordered partition. In the copy for $S$, read all first-register
bits outside $S$ in the computational basis. Broadcast them and subtract
their known contributions from the second registers.
Across all copies the surviving first bits $x_i$ are uniform in
superposition and party $r$ holds one parity for every class,
\[
 y_r^S=\sum_{i\in S} A_{ri}x_i\quad\text{in }\F.
\]
To insert each cross-class edge exactly once, party $r$ applies
the controlled sign $(-1)^{x_r y_r^S}$ for each class $S$ earlier
than its own. It remains to supply the internal edges. Related procedures join two-colourable
subgraphs in entanglement purification \cite[\S V]{purify}.

\newpage
\begingroup\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}\setlength{\parskip}{0pt}
\subsection{Internal edges from neighbourhoods}
For each $r\notin S$ the neighbours of $r$ in $S$ specify a clique.
Use its incidence vector as in \cite[Lemma 10]{clique}.
We require coefficients $\lambda_r^S\in\F$ with
\begin{equation}\label{eq:cliques}
 (A_{ij})_{i<j,\ i,j\in S}
   =\sum_{r\notin S}\lambda_r^S
          (A_{ri}A_{rj})_{i<j,\ i,j\in S}.
\end{equation}
If $\lambda_r^S=1$, party $r$ applies $\ii^{y_r^S}$. For the
integer sum $m=\sum_{i\in S} A_{ri}x_i$ we have
\[
 \ii^{\,m\bmod 2}=\ii^m(-1)^{\binom m2}.
\]
Single-qubit phases at the neighbours cancel $\ii^m$. The remaining
sign supplies exactly the clique edges. Finally measure all parity
qubits in the $X$ basis. The resulting signs are linear in $x$ and
are cancelled locally after broadcasting the outcomes.
Only Clifford operations and Pauli measurements were used.

\paragraph{Arbitrary graphs.}
Ramsey's bound gives cliques or independent sets of size $\Omega(\log s)$
until fewer than $\sqrt s$ vertices remain. Take those singly.
Only cliques need signs. A member $r$ adds $x_r$ into $y_r^S$, applies
$\ii$ on parity one and undoes the addition. Each $i\in S$ applies
$\ii^{-x_i}$. This gives all clique edges by the same identity.
Erase parities as above. This inside witness bypasses \eqref{eq:cliques}.

\paragraph{Typical class size.}
For large $s$, set $t=\lfloor\sqrt{2s}\rfloor-1$.
Fix $b=\lceil s/t\rceil$ classes of size at most $t$ independently
of the graph. For any one class $S$, the $s-|S|$ outside rows
$(A_{ri})_{i\in S}$ are independent and uniform. If the clique
vectors fail to span, a nonzero binary polynomial
$f(x)=\sum_{i<j}h_{ij}x_ix_j$ vanishes on all outside rows.

Write $M$ for the symmetric zero-diagonal matrix of coefficients
and $\rho$ for its rank. For uniform $x$, $\Pr(f(x)=0)\le3/4$,
by fixing all but the two bits of one mixed term. At high rank we
use the quadratic bias estimate of \cite[Lemma 3.2]{walk}. For
independent uniform $x,h$, orthogonality gives
\[
 \big(\mathbb E_x(-1)^{f(x)}\big)^2
 =\mathbb E_{x,h}(-1)^{f(h)+x\trans Mh}
 =\mathbb E_h(-1)^{f(h)}\mathbf1_{\{Mh=0\}}\le 2^{-\rho}.
\]
Put $R=\lceil4\log_2 s\rceil$. At most $2^{2tR}$ matrices have
rank at most $R$, by factoring through $\F^R$. Each determines $f$.
For larger ranks $\Pr(f=0)\le(1+s^{-2})/2$. Both bounds increase with class size.
Summing over polynomials and classes bounds failure by
\[
 b\left(2^{2tR}(3/4)^{s-t}+2^{\binom t2-s+t}e^{1/s}\right)
 =2^{-\Omega(\sqrt s)},
\]
since $tR=o(s)$ and $t(t+1)/2\le s-\sqrt{2s}/2$.
Binary elimination finds the coefficients, proving the upper bound.

\paragraph{Limit of \eqref{eq:cliques}.}
The property passes to subsets by restricting the same witnesses.
For fixed $S$ of size $u$, condition on its edges to the complement.
The span has size at most $2^{s-u}$ and the internal edge vector is
still uniform. For $u=\lceil\sqrt{2s}+2\log_2s\rceil$ the chance
that any such $S$ works is at most
\[
 \binom su 2^{s-u-\binom u2}
 \le 2^{u\log_2s+s-u(u+1)/2}=2^{-\Omega(\sqrt s\log s)}.
\]
Otherwise all classes have size at most $u-1$. The number of classes
must then be at least $s/(u-1)=\sqrt{s/2}-O(\log s)$.
\endgroup

\newpage
\section{The best fidelity under stabilizer operations}\label{sec:criterion}
A protocol can choose its local operations after seeing $A$. To
bound all such choices, we replace each local circuit by the array
of its matrix entries. The size of this array depends only on the
number of input qubits, even if the protocol uses many ancillas.

Fix $k\ge0$, set $d=2k+1$ and work over $\F$. At each party take
$V=\F^d$ with the first $2k$ coordinates in pairs and the final
one for the output. Define
\[
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}^{\oplus k}\oplus[1],
 \qquad [v,w]=v\trans Jw,\qquad \pi(v)=v_d=[v,v].
\]
Use $\pi$ also coordinatewise on $V^s$. For each party choose a
subspace $E_i\le V$ and a symmetric bilinear form $C_i$ on $E_i$.
Write $E=\bigoplus_i E_i$ and $C=\bigoplus_i C_i$. Define
\begin{align}
 M_A(x,z)&=C(x,z)+\sum_{i,j} A_{ij}[x_i,z_j],
       \qquad x,z\in E, \label{eq:MA}\\
 H_A&=\pi(\rad M_A),\quad
 h_A=\dim H_A,\quad h_k(A)=\max_{(E_i,C_i)_i} h_A .\label{eq:max}
\end{align}
Here $\rad M_A$ consists of the vectors pairing to zero with all of
$E$. Only the last quantity in \eqref{eq:max} maximizes over local data.

\begin{theorem}\label{thm:criterion}
Given $k$ copies of $\C_{T_A}$, the largest squared fidelity
$\langle T_A|\rho|T_A\rangle$ attainable by stabilizer operations is
\[
 F_k(A)=2^{h_k(A)-s}.
\]
The bound holds conditional on any event of positive probability.
One deterministic protocol attains it on every nonzero branch
with a single simultaneous broadcast. In particular, exact recovery is possible
if and only if $H_A=\F^s$ for some local data.
\end{theorem}

\paragraph{Why the form appears.}
Apply Hadamards to the character registers, giving \eqref{eq:pair}
by local Cliffords. A fixed pure branch has one local linear map
from $2k$ qubits to one qubit at each party. Its entries jointly
index the input pairs and output bit. If $z_i\in V$ collects these
bits at party $i$, multiplying the input phases by the desired
output sign gives
\begin{equation}\label{eq:joint}
 (-1)^{\sum_{i<j}A_{ij}[z_i,z_j]} .
\end{equation}
Each input pair contributes the two crossed products on an edge,
and the output contributes the product of the final bits.
The polarization of \eqref{eq:joint} contributes precisely the
$A$-term of \eqref{eq:MA}. The local arrays will supply $C$.

\paragraph{Computing the dimension.}
Choose a basis for $E$ and write the form and projection as matrices
in this basis. Rank-nullity gives
\[
 h_A=\dim\ker M_A-\dim(\ker M_A\cap\ker\pi)
     =\operatorname{rank}\begin{pmatrix} M_A\\ \pi\end{pmatrix}
      -\operatorname{rank} M_A .
\]
This evaluates a proposed choice by binary elimination.
Maximizing over the local choices can be expensive.

\newpage
\subsection{Proof of Theorem~\ref{thm:criterion}}
Refine the classical choices and measurements, including computational
basis readings of any discarded registers. A mixture of stabilizer
ancillas may likewise be refined to pure preparations. Fidelity with
the pure target averages over these refinements, so an upper bound
for each nonzero pure branch suffices.

The entries of each local map form a stabilizer vector up to scale.
Indeed, apply that party's fixed sequence to halves of local Bell
pairs and condition on the prescribed results. Adding an ancilla
takes the product of stabilizer groups. Cliffords conjugate the group. If some stabilizer anticommutes with a measured Pauli, keep the
commuting half of the group and adjoin the measured Pauli with its
observed sign. The new group fixes the branch and has the old order,
so the branch is again a pure stabilizer state. If all
stabilizers commute with the measurement, its result is fixed by the
one-dimensional fixed space and the opposite result has zero weight. A measured computational bit may be
removed by eliminating its signed $Z$ from the other generators.
Thus the array has affine support with direction $E_i$ and, after
translation, phase with polarization $(-1)^{C_i}$ for a symmetric
binary form $C_i$, by Section~\ref{sec:labels} or
\cite[Theorem 5]{dehaene}.

\paragraph{Counting nonzero overlaps.}
Translate the product support to $E$, writing $z=z^0+x$.
Multiply the local phases by \eqref{eq:joint} and divide by their
combined value at $x=0$. The result is a phase $Q$ with
\[
 Q(x+w)=Q(x)Q(w)(-1)^{M_A(x,w)}.
\]
The states $Z^\lambda T_A$, $\lambda\in\F^s$, form an orthonormal
basis by character orthogonality. Up to a common normalization and
the sign $(-1)^{\lambda\cdot\pi(z^0)}$, the branch coefficients
in this basis are
\begin{equation}\label{eq:Walsh}
 S_\lambda=\sum_{x\in E}Q(x)(-1)^{\lambda\cdot\pi(x)} .
\end{equation}
Choose $\lambda_0$ with $S_{\lambda_0}\ne0$. Translating by any
$r\in\rad M_A$ forces $Q(r)(-1)^{\lambda_0\cdot\pi(r)}=1$.
Hence $S_\lambda$ vanishes unless $\lambda-\lambda_0\in H_A^\perp$.
Conversely, if $\mu\in H_A^\perp$, the functional $\mu\cdot\pi$
annihilates $\rad M_A$, so equals $M_A(w,\cdot)$ for some $w\in E$
by symmetry and rank-nullity. Translation by $w$ gives
$|S_{\lambda_0+\mu}|=|S_{\lambda_0}|$.
The normalized branch therefore has exactly $2^{s-h_A}$ nonzero
coefficients of equal modulus. Its squared fidelity is zero or
$2^{h_A-s}$.

\paragraph{Attaining the bound.}
Choose maximizing data. In basis coordinates $u$ on $E_i$ with
matrix $(c_{ab})$ for $C_i$, prepare the uniform local state on $E_i$
with phase
\[
 \ii^{\sum_a c_{aa}u_a}(-1)^{\sum_{a<b}c_{ab}u_au_b}.
\]
The exponent of $\ii$ is an integer sum. The polarization is $(-1)^{C_i}$.
Start in $\ket{0^d}$, apply Hadamards to the first $\dim E_i$ qubits,
then the indicated phase gates and controlled signs. Encode by a
binary basis change extending the chosen basis to $V$.
Bell-measure each input against its matching coordinate in the local
state, keeping the final qubit. Each Bell bra is proportional to
$\sum_b(-1)^{vb}\langle b,b+u|$ for outcome bits $u,v$.
It shifts indices and inserts a linear sign without conjugating
the prepared amplitudes, preserving the directions and polarizations.
Broadcast the results. On a basis of $\rad M_A$ solve
$(-1)^{\lambda_0\cdot\pi(r)}=Q(r)$ by binary elimination with free
bits zero. On each nonzero branch the solutions form precisely the
nonvanishing coset above. Applying $Z^{\lambda_0}$ gives the claimed
fidelity.\hfill$\square$

\newpage
\section{Counting possible outputs on a random graph}\label{sec:count}
The same matrix $A$ occurs in the input and the target. It is
therefore important to count constraints on a \emph{single} random
symmetric matrix. We prove a bound that also controls approximate
preparation.

\begin{theorem}\label{thm:tail}
Let $A$ be drawn from $G(s,1/2)$ and let $t=\lceil\sqrt{s}\rceil\ge8$.
Except with probability at most $s\,2^{-s/2}$, simultaneously for all
$k\ge0$,
\[
 F_k(A)\le\min\{1,2^{-s+(4k^2+6k+4)t}\},
 \qquad \cstab(A)>\sqrt{\frac{s}{4t}}-1 .
\]
In particular $k=o(s^{1/4})$ gives squared fidelity at most
$2^{-s+o(s)}$, even with postselection.
\end{theorem}

\noindent
For fixed squared fidelity $\delta\in(0,1]$, the first inequality requires
$(4k^2+6k+4)t\ge s+\log_2\delta$. Thus even approximate preparation costs
at least $(1/2-o(1))s^{1/4}$ copies. The proof counts tuples of output strings
that can be lifted to the radical. Requiring a particular row span
makes the degeneracy of the pairing manageable.

\subsection{Many tuples if the projection is large}
Fix $k$, spaces $E_i$ and forms $C_i$. For the moment let $t\ge1$
be arbitrary. For $U\le V$, let $N_U(A)$ count ordered output tuples
$(y^1,\ldots,y^t)\in(\F^s)^t$ admitting lifts
$x^a\in\rad M_A$ with $\pi(x^a)=y^a$ whose rows
\[
 X_i=(x_i^1,\ldots,x_i^t),\qquad 1\le i\le s,
\]
span exactly $U^t$. Count each output tuple only once for each $U$,
however many lifts it has. Weight a space of dimension $b$ by
$w_b=2^{-bt(bt+1)/2}$. We claim
\begin{equation}\label{eq:many}
 \sum_{U\le V} w_{\dim U} N_U(A)\ \ge\
 2^{h_A t-d(d+1)t^2/2-1}.
\end{equation}

Choose a linear section $L:H_A\to\rad M_A$ of $\pi$ and start with
$Y=H_A$. Let $U$ be the span of all $(Ly)_i$ for $y\in Y$ and all $i$.
For each nonzero functional $f$ on $U$ consider
\[
 Y\longrightarrow\F^s,\qquad y\longmapsto
       \big(f((Ly)_i)\big)_{i=1}^s .
\]
If any such map has rank at most $t\dim U$, restrict $Y$ to its kernel
and recompute $U$. Its dimension drops by at least one since all
remaining coordinates lie in $\ker f$. The total loss of dimension
in $Y$ is at most $t(d(d+1)-b(b+1))/2$, where $b$ is the final
dimension of $U$.

Now take independent uniform $y^1,\ldots,y^t$ in $Y$ and put
$x^a=Ly^a$. For a nonzero functional on $U^t$, condition on all but
one sample corresponding to a nonzero component. Annihilating all
rows requires a map of rank at least $t\dim U+1$ to take one specified
value. The chance is at most $2^{-t\dim U-1}$. There are fewer than
$2^{t\dim U}$ such functionals, so at least half of the tuples span
as required. Their contribution to the sum is at least
$w_b 2^{t\dim Y-1}$. Since $bt(bt+1)\le b(b+1)t^2$ this proves
\eqref{eq:many}.

\newpage
\subsection{Removing degenerate directions}
Fix $U$ and let $R$ be the radical of $[\cdot,\cdot]$ on $U$.
Since $\pi(v)=[v,v]$, the output bit vanishes on $R$. This explains
the choice of a direct power $U^t$. On a general subspace of $V^t$
vanishing of the self-pairing would control only the sum of the
$t$ output bits. Put $\bar U=U/R$ and define
\[
 W=E\cap U^s,\qquad F=E\cap R^s,\qquad
 W_0=\{x\in W:C(x,F)=0\}.
\]
Every lift counted by $N_U$ belongs to $W_0$ since it is radical and
the $A$-term vanishes on $W\times F$. The image $P$ of $W_0$ in
$\bar U^s$ carries an induced form $\bar C$, because
$C(W_0,W_0\cap F)=0$. The projection to output strings is also
well defined on $P$. For fixed local data and $U$ these spaces are independent of $A$.

The projected lifts $p^1,\ldots,p^t\in P$ have rows
$P_i=(p_i^1,\ldots,p_i^t)$ spanning $\bar U^t$. Testing their radical
equations against $W_0$ and summing gives the necessary conditions
\begin{equation}\label{eq:random-test}
 \sum_a \bar C(p^a,z^a)+
       \sum_{i,j} A_{ij}\langle P_i,Z_j\rangle=0
 \qquad ((z^1,\ldots,z^t)\in P^t),
\end{equation}
where $Z_j=(z_j^1,\ldots,z_j^t)$ and the pairing is the direct sum
of the induced nondegenerate pairings on $\bar U$. Each projected
tuple determines one output tuple. Thus counting projected tuples
satisfying these conditions gives an upper bound for $N_U$.

\subsection{How many independent edge constraints?}
Fix a projected tuple whose rows span $\bar U^t$, and put $r=t\dim\bar U$. We claim the affine
system \eqref{eq:random-test} has coefficient rank at least
\[
 t\dim P-r(r+1)/2
\]
in the independent bits $A_{ij}$ for $i<j$. The kernel of the map
from tests in $P^t$ to coefficient vectors consists of those $Z$
with $\langle P_i,Z_j\rangle=\langle P_j,Z_i\rangle$ for every $i,j$.
A relation $\sum_i c_i P_i=0$ therefore implies
\[
 \left\langle P_j,\sum_i c_i Z_i\right\rangle
   =\left\langle\sum_i c_i P_i,Z_j\right\rangle=0
 \qquad\text{for all }j .
\]
The $P_j$ span and the pairing is nondegenerate, so
$\sum_i c_i Z_i=0$. Thus $Z_i=S P_i$ for a unique linear operator
$S$ on $\bar U^t$, and $\langle v,Sw\rangle$ is symmetric. Such
operators form a space of dimension $r(r+1)/2$ by nondegeneracy.
This proves the rank claim.

There are at most $2^{t\dim P}$ such spanning tuples. Each satisfies
the equations with probability at most $2^{-t\dim P+r(r+1)/2}$,
including the possibility of inconsistency. Multiplication gives
\begin{equation}\label{eq:expect}
 \mathbb E N_U(A)\le 2^{r(r+1)/2}\le 1/w_{\dim U}.
\end{equation}

\newpage
\subsection{Allowing the protocol to depend on the graph}
There are at most $2^{d^2}$ choices of $U$, by listing $d$
generators padded with zeros. Combining \eqref{eq:many}
and \eqref{eq:expect} with Markov's inequality, for any threshold $m$
and fixed local data we obtain
\begin{equation}\label{eq:markov}
 \Pr(h_A\ge m)
 \le 2^{1+d^2+d(d+1)t^2/2-mt}.
\end{equation}

At one party let $a_d$ count the possible pairs of a subspace of
$\F^d$ and a symmetric bilinear form on it. Then
\[
 a_0=1,\qquad a_d=(1+2^d)a_{d-1},\qquad
 a_d=\prod_{j=1}^d(1+2^j)<2^{d(d+1)/2+1.3}.
\]
Indeed pairs supported in a fixed hyperplane give $a_{d-1}$ choices.
Otherwise fix the intersection with the hyperplane, of dimension
$b$, and the restricted form. A vector outside the hyperplane
modulo the intersection gives $2^{d-1-b}$ possible extensions of the
subspace. Its pairings with a basis of the intersection and with
itself give $2^{b+1}$ extensions of the form. This proves the
recursion. For the bound use
$\prod_{j\ge1}(1+2^{-j})\le(135/64)e^{1/8}<(135/64)(8/7)<2^{1.3}$.

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Set $t=\lceil\sqrt{s}\rceil$ and $m=(d(d+1)+2)t=(4k^2+6k+4)t$.
If $m>s$ the event $h_k(A)\ge m$ is empty. Otherwise take a union
bound in \eqref{eq:markov} over all $a_d^s$ local choices. Using
$s\le t^2$, the base-two logarithm of the bound is at most
\begin{align*}
 1+d^2+s\log_2 a_d+d(d+1)t^2/2-mt
 &\le 1+d^2-0.7t^2 \le -s/2,
\end{align*}
since $m\le s$ implies $d^2\le t$ and $1+t\le0.2t^2$ for $t\ge8$.
At most $s$ values of $k$ need consideration. Off this exceptional
event $h_k(A)<(4k^2+6k+4)t\le 4(k+1)^2t$ simultaneously.
Apply Theorem~\ref{thm:criterion}. Exact recovery requires $h_k(A)=s$,
which gives the strict copy bound.
\end{proof}

\noindent
This completes Theorem~\ref{thm:graph}. The gap between the fourth
root and the square root remains for general stabilizer protocols.

\paragraph{The case of no input.}
At $k=0$ each $E_i$ is zero or $\F$. On the set $S$ of sites with
$E_i=\F$, the projection is the identity and $M_A=A[S]+D$ for a
diagonal matrix $D$. Thus $h_0(A)$ is the largest nullity over $S,D$,
the known formula for the nearest stabilizer product state
\cite[Lemma 9]{grier}. Tripodo \cite[Corollary 15]{tripodo} obtains
two-point concentration for this case. With code copies, the same
random edges enter all input pairs and the output. Only the
\emph{projected} radical controls fidelity.

\paragraph{A bound with additional resources.}
Consider separately $m$ extra qubits in any joint state $\sigma$
independent of the inputs, possibly shared among the parties.
Keep the operations unchanged. If an event has probability $p$ and
conditional squared fidelity $F$, then
\[
 pF\le 2^m F_k(A).
\]
Indeed $\sigma\le 2^m(I/2^m)$ in positive operator order. Apply the
successful completely positive map and test against the target
projector. The maximally mixed replacement is a product of free local
mixtures, so its unnormalized overlap is at most $F_k(A)$.
Thus for typical graphs, $k=o(s^{1/4})$ and $pF=2^{-o(s)}$ require
$m\ge s-o(s)$.

\newpage
\appendix
\section{A subgroup without an additive choice of lifts}\label{sec:example}
For an example of the protocol in Section~\ref{sec:conversion}, take
\begin{align*}
 G&=(\Z/2)\times(\Z/4)\times(\Z/4)\times(\Z/2),\\
 D&=\{(b,u,v,w)\in G:b\equiv u\equiv v\pmod2\},\\
 q(b,u,v,w)&=\exp\left(\frac{2\pi\ii}{8}(4bw+u^2+2uv+2v)\right).
\end{align*}
The expression for $q$ is well defined modulo the local orders.
It has bicharacter polarization by expansion. Such a phase on $D$
does give a stabilizer state. For each $a\in D$, the Paulis with
scalar $q(a)$ and characters extending $B(a,\cdot)$ fix the state
by \eqref{eq:polar}. These operators form a group of size $|G|$,
so its fixed space has dimension one by the trace calculation in
Section~\ref{sec:labels}.

The successive groups $L_i$ are $\Z/2,\{0,2\},\{0,2\},\Z/2$.
Choose representatives $0,1$ for the middle two quotients and $0$
for the others. For zero prefixes and the unshifted cells in
Lemma~\ref{lem:select}, the rows summing to $z=(b,u,v,w)$ are
\[
 (b,b,b,0),\quad (0,u-b,0,0),\quad (0,0,v-b,0),\quad (0,0,0,w).
\]
The lift of $b$ to $\Z/4$ cannot be additive, since every odd
residue has order four. Party three adds the first row's third entry
to $v-b$ while that entry is still present. When the first row is
finally erased, the Fourier reading at party three contributes the
phase $\gamma(b)$ with $b$ lifted to zero or one. Party one can
invert that phase by a lookup on its remaining bit.

Two code copies give two outputs. The accompanying program checks
all $256$ output amplitudes on each of the $512$ initial measurement
branches.

\end{document}